\documentclass[11pt]{article}
\usepackage[margin=1.13in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The first ten asymptotic subranks of three-tensors},
  pdfauthor={Dev Pratap Singh},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\widetilde Q}
\newcommand{\sR}{\widetilde{\operatorname{SR}}}
\newcommand{\M}{\mathcal M}

\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\field}{\mathbb F}
\newcommand{\threshold}{\delta}
\newcommand{\face}{\rightsquigarrow}
\title{The first ten asymptotic subranks of three-tensors}
\author{Dev Pratap Singh}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Gesmundo and Zuiddam asked which asymptotic subrank comes immediately after that
of the three-dimensional null algebra. Liu showed that over algebraically
closed fields it is their candidate, $2.75510461\ldots$, attained by multiplication
in $\mathbb{F}[t]/(t^3)$. We give a different proof of this and determine the
next four values. Counting zero, this gives
the first ten values of both asymptotic subrank and asymptotic slice rank over
every field $\mathbb{F}$.
The ninth value requires a factor of dimension at least four. To detect it we
compress two factors to dimension three while keeping four independent slices.
A classification of the resulting matrix spaces and a rigidity argument for
varying compressions exclude all intervening values.
\end{abstract}

\section{The first ten values}\label{sec:list}

How much diagonal structure can one extract from large powers of a tensor?
For three-tensors, the smallest possible exponential growth rates are separated
by gaps. Christandl, Gesmundo and Zuiddam~\cite{CGZ} found the first gaps.
Gesmundo and Zuiddam~\cite{GZ} extended the list to the multiplication tensor of
the null algebra $\field[x,y]/(x,y)^2$ and asked for its successor
\cite[Section~5, Question~1]{GZ}.

The question comes with a candidate. Strassen's computation of the asymptotic
subrank of truncated polynomial multiplication gives a value near $2.7551$ in
dimension three~\cite{Str91,CVZ23}. The issue is whether any tensor, of any
format, can have a value strictly between the two. Liu proved that
the interval is empty over algebraically closed
fields~\cite[Theorem~1.1]{Liu}, using isotopes of three-dimensional unital algebras.
For complex tensors of format $3\times3\times3$ Liu also showed that the next
value is $2\sqrt2$ \cite[Theorem~1.4]{Liu}. The proof here is different. It treats a
tensor as a space of matrices and continues the classification, in all formats, up to
\[
 \threshold=1+\frac{3}{2^{2/3}}.
\]

\begin{theorem}\label{thm:list}
Over every field $\field$, the possible values of $\Q$ on finite-dimensional
three-tensors in $[0,\threshold]$ are exactly those in Table~\ref{tab:ten}.
The same list holds for $\sR$. Moreover, if $\Q(T)<\threshold$ then
$\sR(T)=\Q(T)$.
\end{theorem}

\begin{table}[htbp]
\centering
\caption{The first ten values, including zero. Each row gives one tensor
attaining the value. Nonintegral entries are rounded down to eight decimal
places. Section~\ref{sec:values} gives exact formulas.}\label{tab:ten}
\medskip
\begin{tabular}{rllr}
\toprule
Position & Tensor & Description & Value \\
\midrule
1 & 0 & Zero tensor & 0 \\
2 & 1 & Pure tensor & 1 \\
3 & $W$ & Dual numbers & 1.88988157 \\
4 & $D_2$ & Diagonal of size two & 2 \\
5 & $A_2$ & Null algebra with unit & 2.68344639 \\
6 & $P_3$ & Truncated polynomials & 2.75510461 \\
7 & $U$ & Upper triangular multiplication & 2.82842712 \\
8 & $L_3$ & $I,E_{12},E_{23}$ & 2.85360549 \\
9 & $L_4$ & $I,E_{12},E_{23},E_{13}$ & 2.88928175 \\
10 & $1\oplus W$ & Direct sum & 2.88988157 \\
\bottomrule
\end{tabular}
\end{table}

The first six entries are known to be the first six values; for the sixth this is due to
Liu~\cite{Liu}. For
complex tensors of format $3\times3\times3$, the seventh is also the next value
\cite[Theorem~1.4]{Liu}. That no other values occur up to the tenth, in any
format, is shown here. The ninth
entry is the first for which three dimensions in each factor no longer suffice.

\begin{corollary}\label{cor:format}
The ninth value occurs in format $4\times3\times3$, but no tensor with all three
local ranks at most three has this value.
\end{corollary}

\paragraph{Proof strategy.}
The entropy formula for tight supports evaluates the examples in the table.
It also provides a short list of supports whose occurrence as a degeneration
forces $\Q\ge\threshold$. To prove the exclusion, we can therefore assume that
none of these supports occurs.

We regard a concise tensor as a space of matrices. The singular case reduces to
a space supported on the union of one row and one column. If the space contains
a matrix of rank at least three, a generic compression to three rows and three
columns has an invertible member. When the original space has dimension at least
four, we can keep four independent matrices in the compression. This extra
dimension matters. Among the spaces with an invertible member and $\Q<\threshold$,
only $L_4$ survives in dimension four or higher. Its normalized matrices all have a
single eigenvalue. Varying the compression then forces the original row and column
dimensions to have been three already.

The classification of complex three-qutrit states~\cite{DGM} gives a useful
comparison for format $3\times3\times3$. The argument here works over the
algebraic closure of an arbitrary field and includes the larger formats.
Neither the proof nor the values in the table depend on a conjecture about
the matrix multiplication exponent.

\section{Preliminaries}\label{sec:prelim}

Write $ijk$ for $e_i\otimes e_j\otimes e_k$ in bases numbered from zero.
A list of words denotes their sum. Let $D_r=\sum_{i=0}^{r-1} e_i^{\otimes3}$
and $W=100+010+001$. A restriction applies a linear map in each factor.
The local ranks are the matrix ranks of the three flattenings. Passing to
the spans used by a tensor gives a \emph{concise} tensor, meaning that its
dimensions are its local ranks. This operation, changes of basis and permutations
of the factors preserve both quantities under consideration.

The subrank $Q(T)$ is the largest $r$ such that $T$ restricts to $D_r$.
The slice rank $\operatorname{SR}(T)$ is the least number of summands each of
which factors as a vector in one factor times a tensor in the other two.
The choice of the single factor can vary between summands. We group corresponding
factors in a tensor power and put
\[
 \Q(T)=\lim_{n\to\infty}Q(T^{\otimes n})^{1/n},\qquad
 \sR(T)=\limsup_{n\to\infty}\operatorname{SR}(T^{\otimes n})^{1/n}.
\]
The first limit exists by supermultiplicativity. We use a limsup for slice rank.

Subrank is at most slice rank, which is at most each local rank. For the first
inequality it suffices to check $\operatorname{SR}(D_r)=r$. In a slice expression
for $D_r$ with $a$ slices singling out the first factor, annihilate their first
vectors by a functional with at least $r-a$ nonzero coordinates. Such a functional
exists by row reduction, setting the free coordinates to one. The contracted
diagonal has matrix rank at least $r-a$, while each remaining slice contributes
at most one.

\paragraph{Fields and degenerations.}
Asymptotic subrank is invariant under extension of the ground field
\cite[Theorem~3.10]{Str88}, \cite[Lemma~6.2]{CGZ}. We recall the argument needed
here. If some local rank is at most two, the first gap theorem
\cite{CGZ,GZ} gives the first four alternatives in Table~\ref{tab:ten} for both
quantities. Indeed over the algebraic closure a nonzero tensor in this range
has a rank-one cut, is equivalent to $W$, or restricts to $D_2$.
Slice-rank upper bounds over the closure descend as explained below.

Suppose now that every local rank is at least three. In particular
$\Q(T)>1$ over the original field~\cite{CGZ}. If a restriction
$T^{\otimes m}\to D_r$ exists over the algebraic closure, its three maps are
defined over some extension of finite degree $d$. Take its $j$th power, expand
the three resulting maps in a basis of the extension, and apply a base-field
linear functional sending $1$ to $1$ to the coefficients of the result.
This realizes $D_{r^j}$ from at most $d^3$ copies in direct sum of
$T^{\otimes mj}$ over $\field$. A fixed power of $T$ supplies $D_{d^3}$.
Taking roots and letting $j$ grow proves the needed descent. Similarly a slice
decomposition over a fixed extension of degree $d$ costs at most $d^2$ times as
many slices over $\field$, by expanding the two parts of each slice. All the
upper bounds below use a single choice of bases for $T$, hence a fixed finite
extension for all powers.

We now work over $k=\overline{\field}$. Generic means on a nonempty Zariski
open subset of the parameter space. Write $T\face S$ if $S$ is
obtained by a sequence of restrictions, basis changes and selections of the terms
of lowest total weight. A weight selection assigns integer weights to the vectors
of each basis and adds the three weights on each term. It is a degeneration, so
$\Q(T)\ge\Q(S)$. For completeness, scaling basis vectors by powers of a parameter
and dividing out the lowest power gives a polynomial tensor with constant term
$S$. If its degree is $d$, interpolation expresses $S^{\otimes n}$ using
$nd+1$ copies of $T^{\otimes n}$ in direct sum. When $\Q(T)>1$, an extra
$O(\log n)$ factors of $T$ supply these copies. We only use this argument
with lower bounds above one and sources whose local ranks are all at least two.
A tensor with a rank-one cut could not lead to any of our witnesses.

\paragraph{Entropy.}
All logarithms are binary. For a probability distribution $p$ let $H(p)$ be
its Shannon entropy and write $h(u)=H(u,1-u)$, with $0\log 0=0$. For $p$ on
a support $S$, let $p_i$ be its three marginals. A support is \emph{tight}
if there are injective integer labelings of the three alphabets whose sum is
constant on $S$. Strassen's tight support theorem~\cite{Str91}, in the form
of~\cite[Theorem~1.1.31]{CVZ19}, gives
\begin{equation}\label{eq:entropy}
 \log\Q(T)=\log\sR(T)=\max_{p\ {\rm on}\ S}\min_i H(p_i)
\end{equation}
for a tensor with tight support and arbitrary nonzero coefficients there.
See also~\cite{BCLSZ,CVZ23}. The upper bound for slice rank holds for
\emph{every} support. Group the words in a power by their joint empirical
distribution $p$. Each group is covered by at most $2^{n\min_i H(p_i)}$
slices, by using the smallest marginal type class. There are only polynomially
many joint types. The matching lower bound on tight supports is the induced
matching part of Strassen's theorem.

\section{The examples and their values}\label{sec:values}

A list $(M_1,\ldots,M_d)$ of matrices denotes the tensor with these matrices as
slices in the first direction. Matrix units $E_{ij}$ use indices $1,2,3$,
while words still use $0,1,2$ for the corresponding coordinates.
For a finite-dimensional algebra we use its multiplication tensor, with the
first two factors recording the inputs and the third the output.

\subsection{The fifth and sixth values}

The three-dimensional null algebra $A_2=k[x,y]/(x,y)^2$ has support
$000,101,202,011,022$ in the basis $1,x,y$. Use weights $(0,1,2)$ on each input
and their negatives on the output. The minimum of the three entropies is concave
and invariant under exchanging the inputs or exchanging $x,y$, so we may average
over both symmetries.
Write $u$ for the probability that a specified input has a nonzero index.
The four nonconstant terms then have mass $u/2$ each, and $000$ has mass $1-2u$.
The input entropies are $h(u)+u$ and the output entropy is $h(2u)+2u$.

The first expression increases on $[0,1/2]$ and the second decreases for $u>1/3$.
Their difference in the order output minus input is strictly concave on $(0,1/2)$,
vanishes at zero, is positive at $1/3$ and is negative at $1/2$. Thus, as in
\cite[Section~6]{Str91} and \cite[Lemma~2.4]{GZ},
\begin{equation}\label{eq:null}
 \Q(A_2)=2^{h(u)+u},\qquad h(2u)-h(u)+u=0,\quad \tfrac13<u<\tfrac12.
\end{equation}
We use the exact definition of $c_2$ in~\cite{GZ}. It gives
$2.68344639853865<c_2<2.68344639853866$.
The printed approximation $2.68664$ in that paper differs from the value of
its defining expression, as Liu observed \cite[Remark~1.5]{Liu}.
Appendix~\ref{sec:numbers} gives a reproducible check.

For $P_3=k[t]/(t^3)$, reverse the output basis. The support now consists of
the six triples with index sum two. At least one marginal has mean at most $2/3$.
Put
\[
 \tau=\frac{\sqrt{33}-1}{8},\qquad Z_\tau=1+\tau+\tau^2.
\]
Comparison with $(1,\tau,\tau^2)/Z_\tau$ bounds the entropy of that marginal
by $\log Z_\tau-(2/3)\log\tau$. Assign mass $\tau^2/Z_\tau$ to each permutation
of $200$ and mass $\tau/(2Z_\tau)$ to each permutation of $110$. The identity
$4\tau^2+\tau=2$ gives total mass one, and each marginal is the comparison law.
Hence
\begin{equation}\label{eq:truncated}
 \Q(P_3)=Z_\tau\,\tau^{-2/3}.
\end{equation}
This recovers the known value in~\cite[Table~1]{Str91} and
\cite[p.~36 of the preprint]{CVZ23}.

\subsection{A path and a direct sum}

Let $U$ be multiplication in the algebra of upper triangular two by two matrices.
In the basis $E_{11},E_{12},E_{22}$ the support is
\begin{equation}\label{eq:path}
 000,\quad 011,\quad 121,\quad 222.
\end{equation}
Tight labelings are $(0,1,2),(0,2,1),(0,-2,-3)$. The uniform distribution
gives entropy $3/2$ on each factor. Conversely, let $Z$ indicate whether the
word lies in the first or second half of \eqref{eq:path}. Each of the first
two coordinates $X,Y$ determines $Z$. Within each half one of $X,Y$ is constant
and the other takes at most two values. Thus
\[
 H(X)+H(Y)=2H(Z)+H(X\mid Z)+H(Y\mid Z)\le 3.
\]
It follows that $\Q(U)=\sqrt8$.

We call a support a \emph{path} if its four words can be ordered so that adjacent
words agree in exactly one coordinate, the three agreements are in different
coordinates, and nonadjacent words have no coordinate in common. These rules
determine \eqref{eq:path} up to permutations of factors and labels. In particular
$(I,E_{ii},E_{ij})$ with $i\ne j$ has this form after replacing $I$ by
$I-E_{ii}$. The same holds for the transposed space.

Reversing the output labels in multiplication in $k[t]/(t^2)$ gives $W$.
Symmetry and concavity show that the uniform law on $W$ maximizes both the
average and the minimum marginal entropy. The value is $h(1/3)$.
In $1\oplus W$, assign mass $p$ to the $W$ summand. Each coordinate identifies
the summand, so the best minimum marginal entropy at fixed $p$ is
$h(p)+p h(1/3)$. This support is tight, as can also be seen from the
representative $002,020,111,200$ with labelings $(0,1,3),(0,1,3),(-3,-2,0)$.
Maximizing over $p$ gives
\[
 \Q(W)=3/2^{2/3},\qquad \Q(1\oplus W)=1+\Q(W)=\threshold.
\]

\subsection{Two triangular matrix spaces}\label{sec:tri}

Consider the following tensors, with $I$ the identity of size three,
\[
 L_3=(I,E_{12},E_{23}),\qquad L_4=(I,E_{12},E_{23},E_{13}).
\]
The support of $L_3$ is $000,011,022,101,212$. For $L_4$ add $302$.
Both are tight. Give the rows weights $(0,1,3)$, the columns the opposite
weights and the slices the initial three or four weights of $(0,1,2,3)$.

\begin{lemma}\label{lem:tri}
Let $J(t)$ be the maximum entropy of a distribution on $\{0,1,2\}$ of
mean $1-t$. Define
\[
 I_3(t)=h(2t)+2t\quad (0\le t\le1/2),\qquad
 I_4(t)=2h(t)\quad (0\le t\le1).
\]
For $i=3,4$ the equation $I_i(t)=J(t)$ has a unique solution $t_i$ in
$(1/5,13/50)$. Then $\Q(L_i)=2^{J(t_i)}$.
\end{lemma}

\begin{proof}
For a random word, let $Y$ be its row and $Z$ its column, numbered from zero.
Put $t=\mathbb E(Z-Y)/2$. The equally weighted mixture of the laws of $Y$
and $2-Z$ has mean $1-t$. By concavity at least one of the two entropies is
at most $J(t)$. For $L_3$ the total mass on the two off-diagonal slices is
$2t$, so the slice entropy is at most $I_3(t)$. For $L_4$ encode the four
slices in order by $00,01,10,11$. The expected number of ones is $2t$.
Subadditivity and concavity bound the joint entropy of these two bits by $I_4(t)$.

For $0<t<1$ the law maximizing $J(t)$ is proportional to $(1,q,q^2)$, where
\begin{equation}\label{eq:geom}
 0<q<1,\qquad Z_q=1+q+q^2,\qquad t=(1-q^2)/Z_q.
\end{equation}
Indeed this law has the prescribed mean and relative entropy gives the upper
bound $J(t)=\log Z_q-(1-t)\log q$. In particular $J'(t)=\log q<0$.
Both $I_i$ increase up to $13/50$. The opposite signs in
Appendix~\ref{sec:numbers} give the stated crossings and hence uniqueness in
the indicated interval. To the left of $t_i$ use the bound $I_i(t)$, and to
the right use $J(t)$. This bounds the minimum entropy on the entire domain,
even where $I_i$ is decreasing.

For equality, take $t=t_i$. Give each short arrow $E_{12},E_{23}$ mass
$d=t$ for $L_3$ and $d=t(1-t)$ for $L_4$. In $L_4$ give $E_{13}$ mass
$t^2$. The diagonal entries, in order, receive masses
\[
 q^2/Z_q,\qquad q/Z_q-d,\qquad q^2/Z_q.
\]
They are positive because $q>1/2$ and $q/Z_q>2/7>13/50$. The row and
reversed column marginals both equal $(1,q,q^2)/Z_q$. The slice marginal is
$(1-2t,t,t)$ for $L_3$, and $((1-t)^2,t(1-t),t(1-t),t^2)$ for $L_4$.
All three entropies therefore equal $J(t_i)$, as required.
\end{proof}

\subsection{Supports that force the endpoint}\label{sec:witnesses}

In what follows we need only lower bounds on a few additional supports.
Coefficients on the indicated words may be any nonzero scalars.

\begin{lemma}\label{lem:witness}
Each support in the following table has asymptotic subrank at least $\threshold$.
The same holds for $D_3$ and for the six permutations of $012$.
\[
\begin{array}{c|l}
 V&002,\ 020,\ 111,\ 200\\
 B&002,\ 011,\ 101,\ 120,\ 210\\
 R_0&000,\ 011,\ 122,\ 220,\ 321\\
 C&000,\ 011,\ 022,\ 101,\ 112,\ 220
\end{array}
\]
\end{lemma}
\begin{proof}
The first support represents $1\oplus W$. The six permutations of $012$ are
tight and the uniform law has uniform marginals, giving value three.
For $B$ and $R_0$ use the following injective weights on the three factors
and integer masses in the order above.
\[
\begin{array}{c|ccc|l}
 &\text{Slices}&\text{Rows}&\text{Columns}&\text{Masses}\\ \hline
 B&(0,1,2)&(0,1,2)&(-3,-1,0)&(6,3,3,5,5)\\
 R_0&(0,-5,-3,-2)&(0,1,3)&(0,-1,2)&(28,28,22,11,11)
\end{array}
\]
Normalize each list of masses to sum to one. All six marginal entropies exceed
$\log(29/10)>\log\threshold$, by the integer test in Appendix~\ref{sec:numbers}.

For $C$ take the weights $(0,1,-2),(0,1,2),(0,-1,-2)$. Distribute mass $1-p$
uniformly on the first three words and mass $p$ uniformly on the last three.
The row and column laws are uniform and the first entropy is $h(p)+p h(1/3)$.
Its maximum is $\log\threshold$.
\end{proof}

For comparison with the complex orbit tables in~\cite{DGM,Singh},
the supports of $A_2,P_3,U,L_3,B,V$ correspond in the notation of~\cite{Singh}
to N14, N10, N11, N07, N06 and N08, respectively, after relabeling and permuting
factors. The proof below does not require the orbit classification.

\section{Reduction to three rows and three columns}\label{sec:reduction}

Make the tensor concise and assume that all local ranks are at least three.
Contracting the first factor identifies its dual with a matrix space
$\M\subseteq k^{m\times n}$. The other local ranks are the dimensions of the
total column and row spans. A basis change in the first factor replaces the list
of slices by another basis of $\M$. Passing to a subspace of slices is a restriction.

\subsection{Compression while retaining a fourth slice}

\begin{lemma}\label{lem:compress}
Let $M\in\M$ have rank at least three and suppose $\dim\M\ge4$.
For a generic pair $L\in k^{3\times m}$ and $R\in k^{n\times3}$,
$LMR$ is invertible and $\dim L\M R\ge4$.
\end{lemma}

\begin{proof}
Fix a four-dimensional subspace $E\subseteq\M$ containing $M$.
We show that $B\mapsto LBR$ is generically injective on $E$.
Fix $[B]\in\mathbb P(E)$ of rank $r$. In the space of pairs $(L,R)$,
the locus $LBR=0$ with $\rank(BR)=j$ has codimension
\begin{equation}\label{eq:codim}
 (r-j)(3-j)+3j.
\end{equation}
Indeed $BR$ ranges freely over the maps $k^3\to\im B$.
The rank-$j$ stratum has dimension $j(r+3-j)$, by choosing its image and a
surjection onto it. Vanishing of $L$ on that image imposes $3j$ more equations.

For $r=1$ the codimension is at least three. The rank-one locus in $\mathbb P(E)$
has dimension at most two since it is closed and misses $[M]$. For $r\ge2$ the
codimension is at least five and the parameter $[B]$ ranges over at most three
dimensions. Thus the incidence of triples $([B],L,R)$ with $LBR=0$ has dimension
less than the space of pairs $(L,R)$. Its projection cannot be dense.
Independently, $\det(LMR)\ne0$ holds on a nonempty open set, since a minor of
size three survives a suitable coordinate projection. The parameter space is
irreducible, so the two open conditions hold together.
\end{proof}

\subsection{When every slice is singular}

We recall the bounded-rank argument behind~\cite[Lemmas~3.5 and 4.3]{GZ}.
For the general theory see~\cite{Atk,EH}. We include the details to make
the field assumptions and the use of conciseness explicit.

\begin{lemma}\label{lem:bounded}
Suppose all matrices in $\M$ have rank at most two. Then, after invertible row
and column operations, either $\M$ is the space of alternating matrices of size
three or $\M$ is supported on the union of one row and one column. In the latter
case, contraction in either of the other two factors gives some matrix of rank
at least three.
\end{lemma}

\begin{proof}
We use the elementary fact that a linear space of matrices of rank at most one
has a common image line or a common row line, in the sense of containment.
Indeed the sum of two rank-one matrices with independent image vectors and
independent row vectors has rank two. If two image lines differ, their row
lines coincide and comparison with both forces every row into that same line.

By conciseness some matrix has rank two. Put it in the form
$M=\diag(I_2,0)$, with the zero block allowed to be rectangular. Write a
variable member as
\[
 S=\begin{pmatrix}B&X\\Y&Z\end{pmatrix},
 \qquad B\in k^{2\times2}.
\]
Take the minors of $M+tS$ involving the first two rows and columns and one
additional row and column. The coefficients in $t$ give
\[
 Z=0,\qquad YX=0,\qquad Y\adj(B)X=0.
\]
In particular $YBX=0$ since $\adj(B)=(\tr B)I_2-B$.
Neither $X$ nor $Y$ vanishes identically. If $X$ had rank two anywhere,
it would have rank two on a dense open set, forcing $Y=0$ identically.
The same argument with the roles reversed shows that both blocks have
rank at most one.

If the images of the $X$ lie in a fixed line, choose it as the first coordinate
line. The equation $YX=0$ forces $Y$ to kill this line. For generic $S$ both
blocks are nonzero, so $YBX=0$ forces $B_{21}=0$. This holds throughout $\M$
and gives support in the first row and second column.

Otherwise the $X$ have a common row line. Conciseness gives $n=3$, as the
total row span is contained in the first two coordinates plus this line.
The generic kernels of $Y$ vary with the images of $X$, so the $Y$ have
a common image line and similarly $m=3$. Write $X=a$ and $Y=b$.
The vectors $a$ span $k^2$. Polarizing $ba=0$ shows that $a=0$ implies $b=0$,
so $b=a^{\mathsf T}J$ for a nonzero alternating matrix $J$ of size two.

For a member with $a=0$ and upper block $B_0$, the identity $YBX=0$ gives
$a^{\mathsf T}JB_0a=0$ for every $a$, on adding this member to one with column
$a$. Thus $B_0$ preserves every line, so is scalar. Take a linear section $B(a)$.
Then $B(a)a$ is proportional to $a$ and hence equals $\ell(a)a$ for a linear
form $\ell$, since the coordinate variables of $a$ are relatively prime.
Subtract $\ell(a)M$. Each row of the resulting upper block is a linear function
of $a$ annihilating $a$, hence a fixed multiple of $a^{\mathsf T}J$.
Subtract those multiples of the last row. Multiplying the first two rows by $J$
now gives the matrices
\[
 \begin{pmatrix}cJ&Ja\\a^{\mathsf T}J&0\end{pmatrix}
 \qquad(c\in k,\ a\in k^2).
\]
They form the full alternating space, including in characteristic two.

It remains to check the other contractions in the row and column case.
In suitable coordinates the tensor has the form
\begin{equation}\label{eq:row}
 v_0 y_0z_0+\sum_{i=1}^{m-1}v_i y_i z_0+
                 \sum_{j=1}^{n-1}w_j y_0 z_j .
\end{equation}
Here $v_i,w_j$ are vectors in the first factor and juxtaposition denotes a
simple tensor. Conciseness makes the $v_i$ with $i>0$ independent, and likewise
the $w_j$. Contract the second factor with a functional taking $y_0$ to one
and $y_i$ to $c_i$ for $i>0$. The columns are
$v_0+\sum_{i>0}c_i v_i,w_1,\ldots,w_{n-1}$. If $n>3$ the last $n-1$
already suffice. If $n=3$, we can choose the first column outside their span
since the first local rank is at least three. Interchanging the last two factors
proves the other assertion.
\end{proof}

\begin{lemma}\label{lem:row}
In \eqref{eq:row} with $m=n=3$, either the tensor is equivalent to $A_2$ up
to permutation or $\Q=\sR=\sqrt8$.
\end{lemma}
\begin{proof}
The pairs $(v_1,v_2)$ and $(w_1,w_2)$ span two planes. If the planes agree,
conciseness forces $v_0$ to lie outside the common plane. Using a common basis
in the two pairs gives the multiplication tensor of $A_2$ with the output first.

Otherwise project the first factor generically to dimension three. The images
of both planes have dimension two and their sum has dimension three. These are
simultaneous nonempty open conditions on the projection. Eliminate $v_0$ by
adding multiples of $y_0$ to $y_1,y_2$ and of $z_0$ to $z_1,z_2$.
Choose new bases of the image planes of the form $(a,b)$ and $(a,c)$,
where $a$ spans their intersection. In the order
\[
 b y_2z_0,\quad a y_1z_0,\quad a y_0z_1,\quad c y_0z_2
\]
the four terms form a path. This gives the lower bound $\sqrt8$.

For the upper bound use the original tensor in \eqref{eq:row}. In every term
at least one of the last two indices is zero. Thus for every support distribution,
one of these two indices is nonzero with probability $u\le1/2$.
Its entropy is at most $h(u)+u\le3/2$. The slice cover in
Section~\ref{sec:prelim} gives the required upper bound on the original format.
\end{proof}

\paragraph{Choosing the slicing direction.}
Call a factor large if its local rank exceeds three. The alternating tensor has
the six-permutation support in Lemma~\ref{lem:witness} and has value three.
By Lemma~\ref{lem:bounded}, unless we have that tensor, at most one factor
can have all its slices of rank at most two.

If there is a large factor, choose one with a slice of rank at least three
whenever possible. Apply Lemma~\ref{lem:compress} in that direction. If no
such choice exists, there is just one large factor and the other dimensions are
three, so Lemma~\ref{lem:row} applies. When there is no large factor, all
dimensions are three and we can choose an invertible slice.

In the remaining cases we have a space of matrices of size three, of dimension
at least three, containing an invertible member. We make that member $I$ by
left multiplication. If there was a compression, the resulting space has
dimension at least four. We now classify these normalized spaces and then
return to the original dimensions in Section~\ref{sec:lift}.

\section{Matrix spaces containing the identity}\label{sec:normalized}

Here and below, a matrix space denotes the tensor whose slices are a basis of
the space. The choice of this basis is immaterial. A matrix of size three is
\emph{cyclic} if its minimal polynomial has degree three.

\begin{proposition}\label{prop:normalized}
Suppose $I\in\M\subseteq k^{3\times3}$, $\dim\M\ge3$ and $\Q(\M)<\threshold$.
Then the tensor is equivalent, up to permuting factors, to one of
\[
 A_2,\qquad P_3,\qquad U,\qquad L_3,\qquad L_4.
\]
If $\dim\M\ge4$, the space has dimension four and is conjugate to
$\spn\{I,E_{12},E_{23},E_{13}\}$. In particular every member then has
a single eigenvalue.
\end{proposition}

We prove the proposition in four steps. Throughout, a diagonal conjugation with
weights $w_i$ gives entry $ij$ weight $w_i-w_j$. We may add a separate constant
to the weights of each slice. Thus an instruction to divide a slice by $t^d$
subtracts $d$ from all its weights before retaining the lowest terms.

\subsection{Three distinct eigenvalues}\label{sec:simple}

Suppose some $A\in\M$ has three distinct eigenvalues. Diagonalize it.
If every member is diagonal then $\dim\M\ge3$ gives the full diagonal
space and the value three. Otherwise choose $B'$ with a nonzero off-diagonal
entry $ij$. In the triple $I,A,B'$, give $i$ uniquely smallest and $j$
uniquely largest conjugation weight. Scaling $B'$ to make its least weight zero
retains just that entry. After rescaling we have $I,A,E_{ij}$.

On the three diagonal positions the first-factor vectors are
$p_l=(1,\lambda_l,0)$, with $\lambda_l$ the eigenvalues of $A$.
Let $k_0$ be the index other than $i,j$. Multiply $p_{k_0}$ by $t$ in a basis
of the first factor consisting of $p_{k_0}$, a second vector in the same
coordinate plane and the third coordinate vector. Multiply row $k_0$ by
$t^{-1}$. In the limit the directions $p_i,p_j$ become nonzero and proportional,
since neither was on the line of $p_{k_0}$. The entries $ii,jj,ij$ now give
a copy of $W$, with a separate scalar on $k_0k_0$. This forces
$\Q\ge\threshold$. The argument applies after permuting factors as well.

We may therefore assume that no member has three distinct eigenvalues.
Cyclicity is open, since it is equivalent to linear independence of $I,A,A^2$.
The matrices with at least two eigenvalues also form an open set.
Indeed binary cubics that are cubes up to scale form the closed image of
$\mathbb P^1$ under $[\ell]\mapsto[\ell^3]$, even in characteristic three.
Apply this to the homogenized characteristic polynomial. Since $\M$ is
irreducible, if it contains a cyclic matrix and a member with at least two
eigenvalues, it contains a cyclic matrix with exactly two eigenvalues.

\subsection{A cyclic matrix with two eigenvalues}\label{sec:double}

By subtracting a scalar, rescaling and conjugating, we can take
$A=E_{33}+E_{12}$. We first restrict the entries that can connect the first
two coordinates to the third.

\paragraph{The entries $23$ and $31$.}
Suppose some slice has a nonzero $23$ entry. In the triple consisting of $I,A$
and this slice, use equal weights on the first two coordinates and a larger
weight on the third. Rescale the slice to keep its $13$ and $23$ entries.
If instead the $31$ entry was nonzero, transpose and swap indices one and two
first, which preserves $A$.

The new slice is a column with nonzero second component. Scale it and conjugate
by $I+sE_{12}$, which commutes with $A$, to make it $E_{23}-E_{13}$.
Replace $I$ by $I-A$ and left multiply the three slices by $I+E_{12}$.
The result is
\[
 E_{11}+E_{22},\qquad E_{33}+E_{12},\qquad E_{23}.
\]
Its support $000,011,122,101,212$ becomes $B$ of Lemma~\ref{lem:witness}
by reversing the column labels. Thus entries $23$ and $31$ vanish throughout
$\M$.

\paragraph{The entry $21$.}
Write an arbitrary member and the characteristic polynomial of its pencil as
\[
 B'=\begin{pmatrix}a&b&c\\d&e&0\\0&f&g\end{pmatrix},
 \qquad \chi(\lambda,t)=\det(\lambda I-A-tB').
\]
Expansion gives
\begin{equation}\label{eq:pencil}
 \chi(\lambda,t)=(\lambda-1-tg)
   \bigl((\lambda-ta)(\lambda-te)-td(1+tb)\bigr)-t^3cfd .
\end{equation}
The discriminant as a polynomial in $\lambda$ vanishes identically in $t$.
Its linear term is $4dt$, since the coefficients of the monic cubic after the
leading one are $-1+O(t),O(t),dt+O(t^2)$. This gives $d=0$ outside
characteristic two.

In characteristic two, the trace is a root of every cubic characteristic
polynomial with a repeated root, because the repeated pair sums to zero.
Substitute $\lambda=1+t(a+e+g)$ in \eqref{eq:pencil}.
The linear coefficient gives $a=e$. The remaining expression is $t^3cfd$,
so $cfd=0$. If $d\ne0$, at most one of $c,f$ is nonzero. By moving the third
conjugation weight above or below the two equal weights we can remove that
entry while keeping the upper left block and $A$. Subtract multiples of $I,A$
from the last slice. We obtain
\[
 I,\qquad E_{33}+E_{12},\qquad b'E_{12}+dE_{21}
\]
for some $b'\in k$. Contracting in the row direction with $(u,v,w)$ gives
\[
 \begin{pmatrix}
 u&v&w\\0&u&w\\dv&b'u&0
 \end{pmatrix},
 \qquad \det=w(dv^2-duv-b'u^2).
\]
The binary quadratic has two distinct linear factors, since $d\ne0$.
Together with $w$ they form three independent linear forms. Choose an
invertible member $M$ of this new space, and a second member $N$ so that the
three factors give distinct ratios on $N$ and $M$. This is possible because
the three forms are independent. Then $M^{-1}N$ has three distinct eigenvalues.
Section~\ref{sec:simple} gives a contradiction. Hence $d=0$ in every characteristic.

\paragraph{The surviving entries.}
The matrices are triangular in the order $1,3,2$. The diagonal of $A+tB'$
in the original order is $(ta,te,1+tg)$, so $a=e$ or the three entries
would be distinct for generic $t$. Subtracting multiples of $I,A$ leaves a
subspace $H$ of $\spn\{E_{12},E_{13},E_{32}\}$, complementary to $\spn\{I,A\}$.

If $H$ uses both $13$ and $32$, some element has both entries nonzero.
Use weights $(2,0,1)$ and divide this element by $t$. The limiting triple is
$I,E_{33},cE_{13}+fE_{32}$ with $cf\ne0$. Splitting $E_{33}$ off from $I$
gives $000,011,122,202,221$, a relabeling of $B$.
Explicitly, first change word order from $(x,y,z)$ to $(y,z,x)$, then apply
the three label lists $(1,2,0),(2,1,0),(0,2,1)$, respectively.
If neither entry occurs, then $H=\spn\{E_{12}\}$, and splitting off
$E_{33}$ leaves $I_2,E_{12}$ on the other two coordinates. This gives
$1\oplus W$.

It remains to consider $13$ alone, after transposing and interchanging the
first two indices if necessary. If some element is $bE_{12}+cE_{13}$ with
$bc\ne0$, replace $I$ by $I-A$ and left multiply by $I+E_{12}$ as before.
On the resulting support $000,011,122,101,201,202$ the weights
\[
 (0,1,0),\qquad(0,0,-2),\qquad(0,0,1)
\]
retain $000,011,122,201$. The word $122$ is isolated and the other three
form $W$. This gives the excluded endpoint again. Thus $H=\spn\{E_{13}\}$,
since otherwise a linear combination would have both entries. The same basis
change gives $000,011,122,101,202$ with coefficients one. Swapping the first
two factors gives $L_3$.

\subsection{A cyclic matrix and a single eigenvalue throughout}\label{sec:single}

We may take $A=E_{12}+E_{23}$ and subtract the unique eigenvalue from each
other slice $B'$. Then
\begin{equation}\label{eq:reverse}
 B'_{21}+B'_{32}=0.
\end{equation}
Indeed $A+tB'$ has trace zero and one eigenvalue, so it is nilpotent if the
characteristic is different from three. In characteristic three the sum of
the principal minors of size two still vanishes, being three times the square
of the eigenvalue. The coefficient of $t$ in that sum gives \eqref{eq:reverse}.

Conjugate with weights $(2,1,0)$ and divide $A$ by $t$. If $B'_{31}\ne0$,
multiply $B'$ by $t^2$. The limiting triple has support $C$ of
Lemma~\ref{lem:witness}. If $B'_{31}=0$ and $B'_{21}\ne0$, multiply $B'$ by
$t$ instead. Both reverse arrows survive by \eqref{eq:reverse}. The support is
\[
 000,\ 011,\ 022,\ 101,\ 112,\ 210,\ 221.
\]
Assign weight one to label zero in the first factor and to label one in the
other two factors, with all remaining weights zero. Only $011$ has weight
three. The six words of weight one become the six permutations of $012$
after changing the row labels by $(2,0,1)$ and the column labels by $(1,0,2)$.
Both cases contradict $\Q<\threshold$.

Every adjusted slice is thus upper triangular, and its diagonal is zero
because its only eigenvalue is zero. Write $\M=kI\oplus H$ with $H$ strictly
upper triangular. Project $H$ onto its $12$ and $23$ entries. If the image
is a line, then $H=\spn\{A,E_{13}\}$ since $\dim H\ge2$ and $A\in H$.
Here $E_{13}=A^2$, so $\M=k[A]$. In a cyclic vector basis this is the
regular representation of $k[t]/(t^3)$, giving $P_3$ up to a permutation
of the factors.

If the projection has rank two and $E_{13}\in H$, then $H$ is the entire
strictly upper triangular space, giving $L_4$. Otherwise $H$ has basis
$E_{12}+aE_{13},E_{23}+bE_{13}$. Conjugation by $I+sE_{12}+tE_{23}$
changes $(a,b)$ to $(a-t,b+s)$. Take $t=a$ and $s=-b$ to obtain $L_3$.

\subsection{No cyclic matrix}\label{sec:noncyclic}

Each member then differs from a scalar matrix by one of rank at most one.
This follows from the Jordan form, since the minimal polynomial has degree
at most two.

Suppose some member has two eigenvalues. We can take it to be $E_{33}$
after translating by a scalar, rescaling and conjugating. For any rank-one
adjusted member $P$, the pencil $E_{33}+tP$ has rank at most two.
Its characteristic polynomial has the factor $\lambda$, and the residual
quadratic has distinct roots for generic $t$, as it does at zero.
If the generic rank were two, this matrix would be cyclic. Indeed its three
eigenvalues would either be distinct or include a double zero with a
one-dimensional kernel. Thus $E_{33}+tP$ has rank at most one for every $t$.
It follows that $P$ is supported in row three or column three.

These two possibilities cannot occur with nonzero entries outside $33$ in
both directions. Otherwise choose one row matrix and one column matrix with
such entries. For their sum $P'$ the pencil $E_{33}+tP'$ still has zero
determinant, but a minor using those two entries is a nonzero multiple of
$t^2$. The preceding quadratic argument again gives a cyclic member.
Up to transposition the adjusted matrices therefore lie in row three.
They span a subspace containing $E_{33}$. If $\dim\M=3$, a basis change in
the first two coordinates gives $I,E_{33},E_{31}$, a path. If $\dim\M=4$,
split off $E_{33}$ and use $E_{31},E_{32}$ as the other two slices. The
support is $R_0$ of Lemma~\ref{lem:witness}, which is excluded.

Finally, suppose every member has one eigenvalue. Subtract this eigenvalue
times $I$ from each member. Any sum of two adjusted matrices has rank at
most two, so is singular. Its only eigenvalue must therefore be zero, and
noncyclicity forces rank at most one. Thus the adjusted matrices form a
linear space of square-zero matrices of rank at most one. They share an
image line or a row line by the rank-one observation in Lemma~\ref{lem:bounded}.
In the common-image case the row vectors annihilate the image line.
Their space has dimension at least two and is contained in a plane, hence
fills that plane. Up to transposition and conjugation the space is
$\spn\{I,E_{12},E_{13}\}$, which gives $A_2$.

This completes the proof of Proposition~\ref{prop:normalized}.

\section{Returning to the original format}\label{sec:lift}

A compression gives a lower bound on the original asymptotic subrank. To obtain the
upper bound, we show that generic compression to $L_4$ rules out additional
rows and columns.

\begin{lemma}\label{lem:lift}
Let $\M\subseteq\operatorname{Hom}(V_0,W_0)$ be concise on both matrix factors,
with $\dim\M\ge2$, and fix $M\in\M$ of rank at least three. Suppose that for
generic $L:W_0\to k^3$ and $R:k^3\to V_0$ with $LMR$ invertible, the matrix
$(LMR)^{-1}LBR$ has a single eigenvalue for every $B\in\M$.
Then $\dim V_0=\dim W_0=3$.
\end{lemma}

\begin{proof}
For fixed $B$ the condition on $\det(xLMR-yLBR)$ is that the binary cubic
be a cube up to scale. By the closedness used in Section~\ref{sec:simple},
it holds for every pair with $LMR$ invertible. In particular, for every pair
with $LMR=I$ the matrix $LBR$ has a single eigenvalue.

If every matrix on a line $A+t v f$ has one eigenvalue, with $v$ a column and
$f$ a row, then $fv=0$. To see this, let $e_2$ be the sum of the principal
minors of size two. For a matrix $X$ with one eigenvalue,
\[
 (\tr X)^2=3e_2(X).
\]
Every minor of size two on the line is affine in $t$, because the direction
has rank at most one. Comparing quadratic coefficients gives $(fv)^2=0$.
This uses no division by two or three.

Fix a normalized pair $LMR=I$. Replacing $L$ by $L+t v f$ with $fMR=0$
preserves normalization. The line argument gives $fBRv=0$ for all $v$.
Thus $\im(BR)\subseteq\im(MR)$ and $MRL$ is the identity on this image.
Likewise, replacing $R$ by $R+t xg$ for $x\in\ker(LM)$ and an arbitrary
row $g$ gives $gLBx=0$. We have proved, for every normalized pair,
\begin{equation}\label{eq:frame}
 BR=MRLBR,\qquad LBx=0\quad(x\in\ker(LM)).
\end{equation}

Put $A=LBR$. Compare the first identity of \eqref{eq:frame} at $R$ and at
$R+xg$, using the second identity to see that $A$ has not changed. We obtain
\begin{equation}\label{eq:compare}
 (gu)Bx=(gAu)Mx \qquad (x\in\ker(LM),\ u\in k^3).
\end{equation}
Fix $g,u$ with $gu=1$. Then $Bx=cMx$ on $\ker(LM)$ with $c=gAu$.
If some $x$ in this kernel had $Mx\ne0$, allowing arbitrary $g,u$ in
\eqref{eq:compare} would give $A=cI$. Equation~\eqref{eq:frame} would then
give $BR=cMR$. Since
\[
 y=RLM y+(y-RLM y),\qquad y-RLM y\in\ker(LM),
\]
we would have $B=cM$ on all of $V_0$. This would hold for every $B\in\M$
with its own scalar $c$, contradicting $\dim\M\ge2$.

Hence $M$ kills $\ker(LM)$, and \eqref{eq:compare} shows that every $B$ kills
it too. Conciseness now gives $\ker(LM)=0$. Since $LMR=I$, the map $LM$ is
also onto, proving $\dim V_0=3$. Finally $By=BRLMy$ lies in $\im(MR)$ for
all $B,y$ by \eqref{eq:frame}. These images span $W_0$, proving $\dim W_0=3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:list} and Corollary~\ref{cor:format}]
Take a tensor with $\Q(T)<\threshold$. Section~\ref{sec:prelim} handles local
ranks at most two. For all other tensors use the choice of slicing direction
in Section~\ref{sec:reduction}. Lemma~\ref{lem:row} settles the singular case.
In format $3\times3\times3$ Proposition~\ref{prop:normalized} leaves only
$A_2,P_3,U,L_3$.

In the compression case, fix the slice $M$ of rank at least three.
Lemma~\ref{lem:compress} keeps at least four independent slices generically.
The compressed tensor is a restriction, so its asymptotic subrank is still
strictly below $\threshold$. Normalize using $LMR$. Proposition~\ref{prop:normalized}
forces dimension four and the single-eigenvalue condition for every normalized
slice. Lemma~\ref{lem:lift} gives exactly three rows and three columns in
the original tensor. Both maps are invertible, so the original tensor is equivalent to $L_4$.

In all cases below $\threshold$, Sections~\ref{sec:prelim}--\ref{sec:reduction}
give $\sR(T)=\Q(T)$. The examples are defined over $\field$ and strictly ordered
by Appendix~\ref{sec:numbers}. The ninth value requires local ranks $(4,3,3)$
up to permutation, as realized by $L_4$. Since $\sR\ge\Q$ and $1\oplus W$
attains $\threshold$ for both invariants, the lists agree through the endpoint.
\end{proof}

\appendix
\section{Checking the order of the values}\label{sec:numbers}

We give rational bounds so that the strict comparisons do not depend on
floating-point rounding. In the following table an entry $(a,d)$ denotes the
open interval $(a/10^d,(a+1)/10^d)$. The parameters are $u$ in
\eqref{eq:null}, $\tau$ in \eqref{eq:truncated}, and $q$ in
\eqref{eq:geom} at the crossing in Lemma~\ref{lem:tri}.
\[
\begin{array}{c|r@{\,,\,}l|r@{\,,\,}l}
 \toprule
 &\multicolumn{2}{c|}{\text{Parameter }(a,d)}&
 \multicolumn{2}{c}{\text{Value }(a,d)}\\
 \midrule
 A_2&4359548774597885&16&268344639853865&14\\
 P_3&5930703308172535&16&27551046130236&13\\
 L_3&673746788828457702&18&28536054957058&13\\
 L_4&711257478305000107&18&28892817547831&13\\
 1\oplus W&\multicolumn{2}{c|}{\text{--}}&28898815748423&13\\
 \bottomrule
\end{array}
\]
For $A_2$ the function $h(2u)-h(u)+u$ has signs $+,-$ at the two endpoints.
For $L_i$ the signs of $I_i(t(q))-J(t(q))$ are likewise $+,-$.
Both intervals in $q$ give $1/5<t(q)<13/50$.
The value bounds follow by monotonicity of $h(u)+u$ and of $J(t(q))$,
respectively. For $P_3$ bracket the positive root of $4\tau^2+\tau-2$ and
bound $Z_\tau^3/\tau^2$ by taking opposite endpoints in numerator and denominator.
For the last row use $4(\threshold-1)^3=27$. Squaring bounds $\sqrt8$.

For the two integer distributions in Lemma~\ref{lem:witness}, a marginal
with counts $n_j$ of total $n$ passes the entropy comparison exactly when
\[
 (10n)^n>29^n\prod_j n_j^{n_j}.
\]
All six pass. For the logarithmic comparisons, first remove powers of two and
write $v=(y-1)/(y+1)$ for $1\le y\le 2$. Then
\[
 0\le\ln y-2\sum_{j=0}^{49}\frac{v^{2j+1}}{2j+1}
 \le \frac{2(1/3)^{101}}{101(1-1/9)}.
\]
Divide the resulting interval by the positive interval for $\ln2$ to obtain
binary logarithms. This suffices for all the signs and brackets above.

\paragraph{Verification.}
The ancillary file \texttt{anc/check.py} checks the stated intervals, integer
inequalities, support relabelings and polynomial identities using the Python
standard library. The proof of the classification is given in the text.

\paragraph{Acknowledgements.}
I used OpenAI Codex extensively to develop and check the proofs, search the
literature, write the verification code and draft the manuscript.

\end{document}